\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=1.1in]{geometry}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}\pdfgentounicode=1
\fi
\hypersetup{pdftitle={Uniform minimum chain partitions of Boolean lattices through dimension 50},
  pdfauthor={Robert Barritz}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem*{pathlengthlemma}{Path-length lemma}
\newcommand{\B}{\mathcal B}
\PaperTitle{Uniform minimum chain partitions of Boolean lattices through dimension 50}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{2}
\PaperEditionDate{23 November 2026}

\begin{document}
\PaperTitleBlock
\begin{abstract}
We construct uniform minimum chain partitions of the Boolean lattice through dimension \(50\).
For odd dimensions \(1,3,5,7,9,11,13,19,21,23,25,27,29,41,43,45,47\),
every prescribed perfect matching of the two middle levels extends to a partition of this kind.
The construction assigns lengths to paths in the lower half and joins them to their complements.
Exact integer flows on classes of sets with fixed rank and marked coordinates
give paths on the full lattice by bipartite matching integrality. The positive
flow arcs control the lifted path lengths. At dimension 49 a four-coordinate certificate pairs halves of four or five vertices so that two five-vertex halves never meet. The two-slice construction gives dimension 50. A counting obstruction at dimension \(49\) identifies a limitation
of freezing three paths per block in a two-coordinate transfer.
\end{abstract}
\PaperAssuranceStatus{The results are provisional. All 38 certificates replayed.
Independent AI reviews examined the earlier constructions and, separately, the
proof that the dimension-49 certificate gives chains on actual subsets and
its dimension-50 consequence. A qualified human mathematical examination
remains outstanding.}

\section{Construction and the middle matching}
Write \(\B_n=2^{[n]}\), ordered by inclusion, and set
\[
 W_n=\binom{n}{\lfloor n/2\rfloor},\qquad s_n=2^n/W_n.
\]
A chain may skip ranks. A partition is \emph{uniform minimum} if it has \(W_n\) chains and
each has \(\lfloor s_n\rfloor\) or \(\lceil s_n\rceil\) vertices. Any chain partition needs
at least \(W_n\) chains, since the middle level is an antichain.

\begin{theorem}[Finite construction and extension]\label{thm:finite}
For every \(0\le n\le50\), there is a uniform minimum chain partition of \(\B_n\).
If \(n\) belongs to
\[
 \{1,3,5,7,9,11,13,19,21,23,25,27,29,41,43,45,47\},
\]
then every prescribed perfect matching between levels \((n-1)/2\) and \((n+1)/2\)
using inclusion edges extends to such a partition.
\end{theorem}

F\"uredi's question asks for exact uniformity in the minimum-width partition.
Hsu, Logan, Shahriari and Towse obtained bounds on the sizes of all chains in
a minimum partition \cite{HLST}. After earlier bounds \cite{TomonBounds}, Tomon
proved that for sufficiently large \(n\) there is a minimum partition into
rank-symmetric chains with sizes between \(0.8\sqrt n\) and \(13\sqrt n\)
\cite[Theorem~4]{Tomon}. Sudakov, Tomon and Wagner obtained asymptotic uniformity for almost all chains
\cite{STW}. Here exactness comes from enforcing two possible sizes at the two ends of each
middle edge. For each odd \(n\) from \(9\) to \(49\), one certificate supplies
the lower-half flow on classes and, where needed, a compatible middle matching.

For \(n=2m+1\), the inclusion graph on ranks \(m\) and \(m+1\) is
\((m+1)\)-regular on both sides. Assigning weight \(1/(m+1)\) to each
edge gives a fractional perfect matching, so bipartite matching integrality
gives a perfect matching. Let \(W=W_n\), \(H=2^{n-1}\), and write \(H=kW+D\), with
\(0\le D<W\). An \emph{anchor} is a set at rank \(m\). Partition all sets of rank at most \(m\)
into descending paths, one per anchor, of \(k\) or \(k+1\) vertices. Exactly \(D\) paths have
\(k+1\) vertices. Call the latter long. Complement a copy of these paths to obtain a
partition of the upper half. The upper path corresponding to anchor \(C\) begins at \(C^c\).
For the edge \(A\subset C^c\) in a middle matching, glue the lower path at \(A\) to the
upper path at \(C^c\). The two anchor sets \(A,C\) are disjoint. The glued
chain has the sum of the two path sizes, and the average full chain size
is \(2^n/W=2k+2D/W\).

If \(2D\le W\), we must avoid pairing two long paths to obtain sizes \(2k\) and \(2k+1\).
If \(2D\ge W\), we can obtain sizes \(2k+1\) and \(2k+2\) by avoiding pairs of short
paths. At equality either rule gives size \(2k+1\) on every edge, by counting the numbers
of the two kinds of endpoints. The number of larger chains follows from the total vertex count.
In either regime, if all anchors that can carry the forbidden length lie in a common
intersecting family, \emph{every} middle matching works with the same lower paths. In the
instances below this family consists of anchors containing one distinguished coordinate.

For the other odd instances we certify a compatible middle matching separately. Such a
certificate can use a marked-pattern class on each side and allow only pairs of classes with
disjoint representatives and at least one endpoint outside the designated family.
A feasible transportation with both marginals equal to the anchor class sizes lifts to a
perfect matching by the same biregularity and integrality argument used below.

\section{From a class transportation to chains}\label{sec:transport}
Choose \(b\) marked coordinates. A nonempty class \(P=(r,p)\) contains the rank-\(r\)
sets whose marked part is \(p\). In the certificates, a pattern is a bit mask
with bit \(i-1\) recording the \(i\)th marked coordinate. Let \(u(P)=r-|p|\) and \(c(P)=\binom{n-b}{u(P)}\).
A strict descending edge from class \(P\) to \(Q\) is possible precisely when
\[
 r_Q<r_P,\qquad p_Q\subseteq p_P,\qquad u(Q)\le u(P).
\]
The permutations of the unmarked coordinates act transitively on each class.
Consequently the resulting incidence is biregular, meaning that each vertex on
a given side has the same number of neighbors on the other side. The same reasoning
applies to disjointness incidences for the center. For two anchor classes those
incidences exist precisely when the marked parts are disjoint and the two
unmarked sizes sum to at most \(n-b\).

For example, in \(n=9\) mark \(x\). The \(56\) rank-four sets containing \(x\) have
three strict subsets each among the \(28\) rank-three sets containing \(x\).
Each member of the smaller rank has six neighbors in the higher rank.
Sending \(28\) units across this class arc assigns \(1/6\) to each incidence,
\(1/2\) out of each higher vertex and one into each lower vertex. The remaining
outflow at the higher vertices can be assigned to other arcs.

For an interval rule let \(I(P)\) be the allowed numbers of vertices strictly after a
vertex of \(P\) along its descending path. For a class edge \(P\to Q\) require
\(1+I(Q)\subseteq I(P)\), and allow termination at \(P\) if \(0\in I(P)\).
The rule may restrict these edges and terminations further by class. A path
following the rule satisfies its intervals by induction from its last vertex.
For example, an anchor with interval \([k-1,k]\) may have either length, while
an anchor with interval \([k-1,k-1]\) must be short.

\begin{lemma}[Weighted Hall for fixed class rules]\label{lem:hall}
Consider all lower-half classes on the left, all nonanchor classes on the right,
and a right exit of mass \(W\). Supply and demand at ordinary classes are their
sizes.
\begin{enumerate}
\item Every feasible class transportation lifts to a path cover whose
successor and exit arcs all carry positive mass in that transportation.
\item A path cover obeying the fixed class edges and terminations exists if and
only if every family \(\mathcal S\) of left classes satisfies
\[
 \sum_{P\in\mathcal S}c(P)\ \le\ \sum_{Q\in N(\mathcal S)}c(Q)
       +W\,\mathbf 1_{\{\mathcal S\text{ contains an exit-enabled class}\}},
\]
where \(N(\mathcal S)\) is the union of the allowed nonanchor neighbors.
\end{enumerate}
\end{lemma}
\begin{proof}
For part~(1), use only class arcs carrying positive mass.
For each such class-to-class arc include all its incidence edges, and for each
positive class-to-exit arc join every vertex of that class to each of \(W\) exit slots.
Spread the mass \(f\) of a class arc \(P\to Q\) evenly over its incidence
edges. By biregularity this gives \(f/c(P)\) at each source vertex and
\(f/c(Q)\) at each target vertex. For an exit arc of mass \(f\), each
vertex of \(P\) sends \(f/c(P)\) and each exit slot receives \(f/W\).
The class marginals therefore give fractional degree one at every vertex
and slot. Matching integrality in this graph yields a perfect matching.
Each nonanchor has one predecessor, and each vertex has one successor or exit.
Ranks strictly decrease along ordinary edges, so cycles are impossible and
every path starts at an anchor. This proves coverage and disjointness.

For part~(2), a path cover gives a transportation by recording each
successor or exit. The Hall inequalities are the transportation cut
conditions, since both sides have mass \(H\). Max-flow/min-cut gives a
feasible class transportation, and part~(1) lifts it.
\end{proof}

The certificates for odd dimensions 9 through 47 use an equivalent circulation: each ordinary vertex class
has a split arc fixed to its mass, each anchor receives its mass from the source, and
there are \(W\) units from sink to source. Conservation at each split class gives
the successor transportation in Lemma~\ref{lem:hall}. In particular the certificate
does not require choosing the same tail for all vertices in a class.
The recorded class flow may spread fractionally before the integral matching is taken.

\begin{pathlengthlemma}
For a given feasible class transportation, let \(L(P)\) be the set of vertex
counts of paths starting in \(P\) in its positive class support. Include \(1\)
when \(P\) has a positive exit arc and include \(1+\ell\) for every positive
successor arc \(P\to Q\) and \(\ell\in L(Q)\). In the cover from
Lemma~\ref{lem:hall}, every path starting at an anchor of class \(P\) has
length in \(L(P)\).
\end{pathlengthlemma}
\begin{proof}
Evaluate the sets in increasing rank, since every successor has smaller rank.
An actual path either exits immediately or takes a positive successor arc and
follows a path counted at its successor. Induction on rank gives the claim.
\end{proof}

This is the step that lets a class certificate control path lengths after lifting.
For each of the 21 quotient certificates, the replay checks that every anchor's
set \(L(P)\) is a nonempty subset of \(\{k,k+1\}\). It also finds the anchor
patterns that can have the length whose pairing is forbidden. A shared
coordinate among these patterns rules out a forbidden pair in any middle
matching. For the remaining dimensions the certified center avoids that pair.

\section{Finite instances and the proof of Theorem~\ref{thm:finite}}
\paragraph{The analytic small cases.}
For \(n=0,1\), the whole lattice is a chain. At \(n=3\), attach the bottom and top
to distinct edges of the prescribed matching. At \(n=5\), attach the five singletons
and five four-sets to distinct middle edges. Each such vertex can divide a unit
uniformly among the comparable middle anchors on its side. Rank biregularity
gives \(1/2\) from each side at every edge of the prescribed matching. An integral
bipartite matching assigns the ten vertices to the ten distinct edges. Append the
bottom to a chain with a singleton and the top to a chain with a four-set. The
result has eight chains of size three and two of size four.
At \(n=7\), give each middle edge one slot per side, with capacity one per slot
and total occupancy between one and two. The \(29\) vertices on each side away
from the middle send a unit each to slots with a comparable middle anchor.
Uniform rank incidence gives load \(29/35\) per slot, hence \(58/35\) per pair.
The slot and pair bounds are integral, so a feasible integral flow exists.
This gives sizes three and four for every prescribed matching. Alternatively,
contract the prescribed middle edges and collect the ranks on each side into
one antichain, dropping comparisons within each collected level as in Hsu,
Logan, Shahriari and Towse \cite[Theorem~2.2]{HLST}.
The levels have sizes \(29,35,29\). The slot loads above, divided by \(29\),
give uniform-marginal couplings across adjacent levels. Composing them gives
normalized matching between the outer levels. Apply the three-level theorem
of Hsu, Logan and Shahriari \cite[Theorem~2.6]{HLS}, then expand the middle pairs.

\paragraph{The quotient certificates.}
The design uses two tails at most for \(9\) through \(21\), relay classes
for \(23\) through \(29\), and descendant intervals for \(31\) through \(47\).
The support report documents these rules and their encodings. The path-length
lemma applies to the positive flow in all three designs. For example, at \(21\)
the positive arcs from pattern-\(1\) anchors lead only to the reserved classes
of pattern \(1\) at ranks eight and nine. Those classes must continue. The only
possible short patterns are \(2,3,7\), all containing the second marked coordinate.

\begin{table}[htbp]
\centering
\begin{tabular}{@{}lcc@{}}
\toprule
Odd dimension & Full chain sizes & Middle matching used in the proof\\
\midrule
\(1,3,5,7\) & \(2;\ 2,3;\ 3,4;\ 3,4\) & prescribed\\
\(9,11,13\) & \(4,5\) & prescribed\\
\(15,17\) & \(5,6\) & certified center\\
\(19,21\) & \(5,6\) & prescribed\\
\(23,25,27,29\) & \(6,7\) & prescribed\\
\(31,33,35,37,39\) & \(7,8\) & certified center\\
\(41,43,45,47\) & \(8,9\) & prescribed\\
\(49\) & \(8,9\) & certified center\\
\bottomrule
\end{tabular}
\caption{The odd-dimensional constructions. The four entries in the first size
cell correspond in order to the four listed dimensions.}
\label{tab:odd}
\end{table}

\subsection*{The four-coordinate construction in dimension 49}
Mark four coordinates and permute the other 45. The lower half has 368
nonempty classes, including 16 anchor masks at rank 24. Write
\(M=\binom{49}{24}=63{,}205{,}303{,}218{,}876\).
The certificate gives 494 positive class-to-class flows and 238 positive
class-to-exit flows. Every left class sends its binomial mass, all 352
nonanchor classes receive theirs, and the exit receives \(M\). This accounts
for all \(2^{48}\) lower subsets. For a supported containment with unmarked
sizes \(u\ge v\), the two incidence degrees are \(\binom{u}{v}\) and
\(\binom{45-v}{u-v}\). Lemma~\ref{lem:hall} gives disjoint descending paths
covering the actual lower half, one per anchor.

The positive-support recurrence yields the following vertex counts. The mask
denotes the marked part of the anchor, encoded as a four-bit integer.
\[
\begin{array}{c|l}
 L(P)&\text{anchor masks}\\ \hline
 \{5\}&0\\
 \{4,5\}&1,5,7,9,11,12,13\\
 \{4\}&2,3,4,6,8,10,14,15
\end{array}
\]
The possible five-vertex halves include anchors with mask zero. To choose a
compatible middle matching, use the certificate's second transportation.
Its 30 positive entries join disjoint masks whose unmarked sizes sum to at
most 45. Both marginals are the corresponding anchor class sizes.
The disjointness graph for a supported pair is biregular: an anchor with
unmarked size \(u\) has \(\binom{45-u}{v}\) partners of unmarked size \(v\),
and conversely. Spreading each entry uniformly over these edges gives
fractional degree one at each actual anchor on each side. Matching
integrality gives a perfect matching on the same support.

Every positive center entry has an endpoint whose only possible half length
is four. Thus every allowed choice of the two lengths sums to eight or nine.
This permits the lower cover and the middle matching to be rounded
independently. For each matched pair \((A,C)\), read the lower path at \(A\)
upwards, then follow the complemented descending path at \(C\).
Disjointness gives \(A\subset C^c\). Each anchor is used once on each side,
and complementation bijects the lower half onto the upper half. The
resulting chains therefore cover every subset exactly once. The proof uses
only the positive class pairs and the unit marginals after rounding.

\begin{center}\small
\begin{tabular}{rrrr}\toprule
Dimension & Minimum chains & Size eight & Size nine\\\midrule
49 & 63,205,303,218,876 & 5,897,775,548,572 & 57,307,527,670,304\\
50 & 126,410,606,437,752 & 11,795,551,097,144 & 114,615,055,340,608\\\bottomrule
\end{tabular}
\end{center}
At 49 the size-nine count is \(2^{49}-8M\); the other \(9M-2^{49}\) chains
have size eight. Copying the partition into the two slices of a new
coordinate doubles both counts. The rank-25 layer has size
\(\binom{50}{25}=2M\), proving minimality for the second line.

\paragraph{Proof of Theorem~\ref{thm:finite}.}
The analytic cases cover \(n=0,1,3,5,7\). For odd \(9\le n\le49\), the
certificate gives a class transportation. Lemma~\ref{lem:hall}(1) and the
path-length lemma turn it into half paths of sizes \(k\) and \(k+1\).
The common-coordinate argument or the certified center then gives the
middle matching specified in Table~\ref{tab:odd}. Complementing the half
paths and gluing gives the claimed partition. The complete size multiplicities are obtained
by writing \(2^n=aW_n+R\), \(0\le R<W_n\). There are \(W_n-R\) chains of size \(a\)
and \(R\) of size \(a+1\). Finally \(W_{2m}=2W_{2m-1}\) by Pascal's identity.
Copy the odd-dimensional partition into both slices of a new coordinate.
Widths and multiplicities double, and each copied chain keeps its size. This
finishes the proof through dimension \(50\).

The support archive lists explicit partitions for \(0\le n\le16\).
The cases \(17\le n\le50\) use quotient certificates and the proof above.

\section{A frozen transfer obstructed at dimension 49}
The construction invites a transfer from \(47\) to \(49\) that freezes most paths.
The following count describes its limit.

Start with lower paths of length \(L\in\{4,5\}\) in \(47\) coordinates.
Write one path as \(A=X_0\supset X_1\supset\cdots\supset X_{L-1}\), and let \(B\)
be the upper anchor matched to \(A\). Add two coordinates, using prefixes \(00,10,01,11\)
for their membership. In the new lower half, the block of this path consists of
\(00B\), the three copies \(00A,10A,01A\), and all four copies of each strict-tail
vertex. The blocks partition the new lower half. In fact the \(00\) slice has old
ranks at most \(24\), the \(10\) and \(01\) slices have ranks at most \(23\), and
the \(11\) slice has ranks at most \(22\).

Call a block a four-anchor block if \(|X_1|=22\), so \(11X_1\) is its fourth anchor.
There are \(g=\binom{47}{22}\) such blocks, since every old rank-\(22\) vertex is the first
tail vertex \(X_1\) of its path. In each such block freeze the paths \(10X_0,\ldots,10X_{L-1}\),
\(01X_0,\ldots,01X_{L-1}\), and \(00B,00X_0,\ldots,00X_{L-2}\).
Each has length \(L\). This leaves \(11X_1\) available. A block with three anchors
has all three available.

\begin{proposition}[Marker capacity at \(49\)]\label{prop:49}
With the three paths above frozen in every four-anchor block, no completion of
the new lower half can put every long anchor in a single coordinate star.
A completion is a partition into descending paths of four or five vertices,
one per rank-\(24\) anchor, containing each frozen path as one of its paths.
\end{proposition}
\begin{proof}
Let \(W=\binom{47}{23}\), \(D=2^{46}-4W\), and \(\Delta=W-g\).
Write \(D_{\rm bad}\) for the number of old long paths in three-anchor blocks.
The new width is \(W'=3W+g=4W-\Delta\), hence \(4D+4\Delta\)
new long paths are needed. The frozen paths supply \(3(D-D_{\rm bad})\)
longs, leaving \(D+4\Delta+3D_{\rm bad}\) to be placed.

For any inherited marker \(x\), exactly \(\binom{46}{21}\) of the remaining
fourth anchors contain \(x\). Even granting all \(3\Delta\) other available
anchors to the star, a necessary condition is
\[
 D+\Delta+3D_{\rm bad}\le\binom{46}{21}.
\]
The two counts are
\[
 D+\Delta=7{,}163{,}440{,}958{,}788,
 \qquad \binom{46}{21}=6{,}943{,}526{,}580{,}276.
\]
The deficit is at least
\(219{,}914{,}378{,}512\). Since there are \(\Delta\) three-anchor blocks, \(D_{\rm bad}\le\Delta<D\).
Thus there is a long four-anchor block. Its frozen \(10\) and \(01\) paths have no new
coordinate in common, excluding those two stars.
\end{proof}
The hypotheses fix both the three frozen paths and the star condition.
The four-coordinate construction instead chooses a compatible center directly.

\section{Scope, further extensions, and assurance}
\subsection*{Scope and further directions}
Version~1 established the range through dimension 48 \cite{V1}. This edition
adds ordinary partitions in dimensions 49 and 50. The prescribed-matching
claim retains the dimensions listed in Theorem~\ref{thm:finite}.
Proposition~\ref{prop:49} gives the limitation of the specified frozen transfer.
The Hall criterion decides feasibility once admissible class rules are chosen.
A uniform method for choosing those rules at larger dimensions remains open.

\subsection*{Research standard, status and verification}
This draft follows the author's published \emph{AI Assisted Mathematical Research
Public Release Standard}, AIM-R v2.6, editorial edition 2 \cite{AIMR}.
Theorem~\ref{thm:finite}, Lemma~\ref{lem:hall} and Proposition~\ref{prop:49} are
candidate results in this edition. Exact replay checks the explicit partitions,
quotient certificates and binomial arithmetic. The lift from classes to actual
subsets is justified by the paper's proof of Lemma~\ref{lem:hall}. No formal proof verification is claimed.

\subsection*{AI assistance}
OpenAI tools assisted with the research and writing, and Claude independently reviewed the proofs.

\subsection*{Tools and computational resources}
Mixed-integer searches using SciPy's HiGHS interface helped select interval labels. The retained witnesses use integer
flows, and the supplied replay uses Python standard-library exact arithmetic without
a numerical solver. See the support report for the separate checks and their scope.

\subsection*{Reproducibility and supporting material}
The companion \nolinkurl{Furedi_Through_50_V2_Support.zip} contains
\texttt{VERIFICATION\_REPORT.md}, exact certificate files, their checkers and the command
\texttt{python -B replay.py} from the extraction root.

\subsection*{Reuse, declarations and corrections}
The original text, checker code and certificate data are available under
CC0~1.0. Cited works retain their own rights.

Robert Barritz is responsible for correction. Report concerns at
\href{https://tally.so/r/XxVr7O}{\nolinkurl{https://tally.so/r/XxVr7O}}
and identify the edition and affected statement. Substantive corrections
will be linked to the affected version in a dated correction record.


\begin{thebibliography}{9}
\bibitem{V1}
R.~Barritz, \emph{Uniform minimum chain partitions of Boolean lattices through
dimension 48}, Version~1 (2026).
\href{https://doi.org/10.5281/zenodo.24253901}{DOI 10.5281/zenodo.24253901}.

\bibitem{HLST}
T.~Hsu, M.~J.~Logan, S.~Shahriari and C.~Towse,
Partitioning the Boolean lattice into a minimal number of chains of relatively uniform size,
\emph{European J. Combin.} \textbf{24} (2003), 219--228.
\href{https://doi.org/10.1016/S0195-6698(02)00133-6}{DOI 10.1016/S0195-6698(02)00133-6}.

\bibitem{HLS}
T.~Hsu, M.~J.~Logan and S.~Shahriari,
The generalized F\"uredi conjecture holds for finite linear lattices,
\emph{Discrete Math.} \textbf{306} (2006), 3140--3144.
\href{https://doi.org/10.1016/j.disc.2005.09.022}{DOI 10.1016/j.disc.2005.09.022}.

\bibitem{TomonBounds}
I.~Tomon, On a conjecture of F\"uredi,
\emph{European J. Combin.} \textbf{49} (2015), 1--12.
\href{https://doi.org/10.1016/j.ejc.2015.02.026}{DOI 10.1016/j.ejc.2015.02.026}.

\bibitem{Tomon}
I.~Tomon, Decompositions of the Boolean lattice into rank-symmetric chains,
\emph{Electron. J. Combin.} \textbf{23} (2016), P2.53.
\href{https://doi.org/10.37236/5328}{DOI 10.37236/5328}.

\bibitem{STW}
B.~Sudakov, I.~Tomon and A.~Z.~Wagner, Uniform chain decompositions and applications,
\emph{Random Structures Algorithms} \textbf{60} (2022), 261--286.
\href{https://doi.org/10.1002/rsa.21034}{DOI 10.1002/rsa.21034}.

\bibitem{AIMR}
R.~Barritz, \emph{AI Assisted Mathematical Research Public Release Standard},
version 2.6, editorial edition 2, 2026.
\href{https://doi.org/10.5281/zenodo.23844700}{DOI 10.5281/zenodo.23844700}.
\end{thebibliography}
\end{document}